\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Chromatic roots of high-girth series-parallel graphs},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Gclass}{\mathcal{G}_{\Delta}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\parcomp}{\mathbin{\|}}

\title{Chromatic roots of high-girth series-parallel graphs}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a fixed integer \(\Delta\ge 3\), let \(R_\Delta(g)\) be the supremum
of \(|q-1|\) over chromatic roots of finite simple \(K_4\)-minor-free
graphs of maximum degree at most \(\Delta\) and girth at least \(g\).
Writing \(k=\Delta-1\), we prove that
\(R_\Delta(g)=\sqrt{k}+\Theta_\Delta(k^{-g/8})\) as \(g\to\infty\).
The upper bound separates the contribution of a terminal path shorter
than \(g/2\) from a term controlled by the two terminal degrees.
For the lower bound we construct networks whose effective
transmissivities have a discontinuous pointwise limit on a real
interval. Together with their closures by paths of two different
lengths, these networks have nonreal chromatic roots accumulating
at a real point of the form \(1+\sqrt{k}+\Theta_\Delta(k^{-g/8})\).
\end{abstract}

\section{Introduction}

How far from \(1\) can a chromatic root lie when every cycle of a
series-parallel graph is long? A forest with \(n\) vertices and \(b\)
components has chromatic polynomial \(q^b(q-1)^{n-b}\), while the
roots of a cycle lie in the closed unit disc about \(1\).
We show that even with arbitrarily large girth, branching allows
roots to accumulate at a distance strictly greater than one.
The maximum degree determines both this limiting distance and the
rate at which the extremal radius approaches it.

We use the term \emph{series-parallel} for graphs with no \(K_4\)
minor. All graphs are finite and simple. We take the girth of a
forest to be infinite. For an integer \(\Delta\ge 3\) and real \(g>0\),
let \(\Gclass(g)\) consist of the series-parallel graphs of maximum
degree at most \(\Delta\) and girth at least \(g\). With \(P_G\)
denoting the chromatic polynomial of \(G\), put
\[
 R_\Delta(g)=\sup\bigl\{|q-1| : G\in\Gclass(g),\ q\in\mathbb C,\ P_G(q)=0\bigr\}.
\]

\begin{theorem}\label{thm:main}
Fix an integer \(\Delta\ge 3\) and put \(k=\Delta-1\).
There are constants \(c_\Delta,C_\Delta>0\) and \(g_0(\Delta)\)
such that for every real \(g\ge g_0(\Delta)\),
\[
 \sqrt{k}+c_\Delta k^{-g/8}
 \ \le\ R_\Delta(g)\ \le\ \sqrt{k}+C_\Delta k^{-g/8}.
\]
\end{theorem}

Royle and Sokal \cite{RS} used two-terminal networks to bound the
chromatic roots of series-parallel graphs in terms of maxmaxflow,
the maximum number of edge-disjoint paths between a pair of vertices.
By keeping track of the degrees at the two terminals, Le \cite{Le}
obtained the sharp asymptotic radius
\((1+o(1))\Delta/\log\Delta\) about \(1\) for series-parallel graphs
of maximum degree at most \(\Delta\) with unrestricted girth, as
\(\Delta\to\infty\). For general graphs of maximum degree at most
\(\Delta\), Bencs and Regts \cite[Theorem~1.2]{BR} give the bound
\(|q|\le 3.60\Delta\) when the girth is sufficiently large in terms
of \(\Delta\). In Theorem~\ref{thm:main} we keep \(\Delta\) fixed
and let the girth tend to infinity.

\subsection*{The scale of the error term}

Write \(x=q-1\). Adding an edge at each end of a network multiplies
its effective transmissivity by \(x^{-2}\). If we combine \(k\)
copies of the resulting network in parallel, the map on the original
transmissivity has derivative \(kx^{-2}\) at zero. This operation
preserves the maximum degree bound when the original terminal
degrees are at most \(k\). The derivative has modulus one at
\(|x|=\sqrt{k}\).

At this radius a path of length \(d\) has transmissivity of modulus
\(k^{-d/2}\). Two distinct terminal paths of length less than
\(g/2\) would contain a cycle of length less than \(g\) in their
union. In Section~\ref{sec:upper} we give the unique short path,
when present, a separate term in the induction. At the cutoff its
contribution has order \(k^{-g/4}\). Increasing the radius by order
\(\delta\) gives a contraction of order \(\delta\) in the critical
series estimate. Applied to an error of order \(\delta\), this leaves
room for terms of order \(\delta^2\), including products of two
errors in parallel composition. We therefore take
\(\delta^2=k^{-g/4}\).

The same balance occurs in the construction of
Section~\ref{sec:construction}. For \(g=4m\), a path of length \(2m\)
supplies the constant term \(x^{-2m}\) of a real recursion. We bound
the recursion from below by a quadratic whose linear coefficient at
\(x=\sqrt{k}\) tends to one as \(m\to\infty\). The quadratic term prevents
small fixed points from existing for \(x\) just to the right of
\(\sqrt{k}\). The upper bound forces a small fixed point a little
farther to the right. We show in Section~\ref{sec:fixed} that the
limit of the iteration must be discontinuous between these two
parameters. In Section~\ref{sec:zeros} we adapt the omitted-value
argument of Bencs, Huijben and Regts \cite[Section~4.1, Lemma~9]{BHR}
to locate chromatic roots near a discontinuity.

\section{Two-terminal networks}\label{sec:networks}

A network is a connected graph with distinct ordered terminals.
Series composition identifies the last terminal of the first network
with the first terminal of the second, retaining the two outer
terminals. Parallel composition \(N_1\parcomp N_2\) identifies the
first terminals with each other and the last terminals with each
other. We start with disjoint copies and retain all edges, so in a
simple network the two parallel factors cannot both contain a
terminal edge. A \emph{two-terminal series-parallel network} is
obtained from single edges by these operations. Its terminal distance
is the length in edges of a shortest path between its terminals.

\subsection{Reduction to networks}

We recall the graph characterisation used in the reduction. For a
network \(N\) with terminals \(s,v\), let \(N+sv\) denote the graph
obtained by adding \(sv\) if it is absent.

\begin{lemma}[{\cite[Theorem~3.3 and Corollary~3.4]{RS}}]\label{lem:graph}
If \(N\) is two-terminal series-parallel, then \(N+sv\) has no
\(K_4\) minor. Conversely, if \(N+sv\) has neither a cut vertex nor
a \(K_4\) minor, then \(N\) is two-terminal series-parallel.
\end{lemma}

\begin{proof}
Gluing along a clique of size at most two preserves exclusion of
\(K_4\). Indeed, at least two of the four branch sets of a putative
minor avoid the clique, and all those avoiding it lie on the same
side by pairwise adjacency. Restrict the remaining branch sets to
that side, including the clique. The clique preserves their
connectivity and mutual adjacency, so that side already contains
the minor. For parallel composition glue the two augmented factors
along \(sv\). For series composition with joint \(w\), glue the
augmented factors to a triangle \(swv\) along \(sw\) and \(wv\),
then delete any unwanted edges. Induction proves the first assertion.

For the converse, induct on the number of edges. The case of two
vertices is immediate. With more vertices, if \(sv\) is present it
cannot be a bridge, since an endpoint would be a cut vertex.
Split off \(sv\) in parallel and apply induction to the connected
remainder, whose augmentation is unchanged.

Suppose now that \(sv\) is absent. Neither terminal cuts \(N\),
since deleting it also removes the added edge. If \(w\) cuts \(N\),
then \(N-w\) has exactly two components, one containing each terminal,
as adding \(sv\) connects them. Restoring \(w\) to each component
gives a series decomposition. Each augmented factor is a minor of
\(N+sv\), obtained by contracting the opposite factor to \(w\).
If \(N-\{s,v\}\) is disconnected and \(N\) has no cut vertex, each
component attaches to both terminals. Restoring both terminals to
each component gives a parallel decomposition, and the augmented
factors are subgraphs of \(N+sv\).

In either decomposition each augmented factor has no cut vertex.
Indeed, after deleting any vertex of the factor, connect any two
remaining vertices by a path in \(N+sv\) avoiding the deleted vertex.
Each excursion outside the factor can be erased if it returns to
the same terminal, or replaced by the augmenting edge if it joins
the two terminals. Thus induction applies to all factors.

In the remaining case \(N\) has no cut vertex and \(N-\{s,v\}\)
is connected. By Menger's theorem there are two internally disjoint
\(s,v\)-paths in \(N\). Both have nonempty interiors. A shortest
path joining these interiors in \(N-\{s,v\}\) meets them only at
its ends. Contract each interior to a vertex and shorten the joining
path to one edge. Together with \(sv\) this gives a \(K_4\) minor
in \(N+sv\), a contradiction.
\end{proof}

Chromatic polynomials multiply over disjoint unions. Gluing two
graphs at a single vertex gives the product of their chromatic
polynomials divided by \(q\), by symmetry of the colours. Thus for
\(q\ne 0,1\) it suffices to prove nonvanishing for connected
\(G\in\Gclass(g)\) with at least three vertices and no cut vertex.
For any edge \(sv\) of such a graph, \(N=G-sv\) is connected and
Lemma~\ref{lem:graph} applies with terminals \(s,v\).

The terminal degrees of \(N\) are at most \(k=\Delta-1\).
This bound holds in every factor of its decomposition. In a parallel
split each terminal degree is a sum of positive degrees. At a series
joint the two positive degrees sum to at most \(k+1\), so each is
at most \(k\). All factors inherit the girth and maximum degree
bounds as subgraphs.

\subsection{Colouring identities}\label{sec:identities}

For a network \(N\), let \(A\) count proper colourings with the
terminals assigned the same prescribed colour, and \(B\) those with
the terminals assigned two prescribed distinct colours in order.
These counts extend to polynomials in \(q\) by inclusion-exclusion
over edges, with a component receiving conflicting prescriptions
contributing zero. Throughout, \(q=1+x\) and \(q,x\ne 0\). Put
\[
 D=A+xB=P_N(q)/q,\qquad
 y=\frac{A-B}{D},\qquad t=-xy,
\]
where the ratios are used when \(D\ne 0\). Here \(y\) is the
effective transmissivity of Royle and Sokal
\cite[equation~(2.28)]{RS} for proper colourings, and \(t\) uses
the normalisation of Le \cite[Section~1]{Le}. Reversing the terminal
order preserves these quantities. For an edge we have \(D=x\),
\(y=-1/x\) and \(t=1\).

Write subscripts for the quantities of the two factors. In series,
\begin{equation}\label{eq:series}
 D=D_1D_2,\qquad y=y_1y_2,\qquad t=-t_1t_2/x.
\end{equation}
Indeed, for integer \(q\ge 2\) the matrix of fixed-colour counts
has diagonal \(A\) and off-diagonal entries \(B\). Summing over
the colour at the joint multiplies the matrices. Their eigenvalues
on the constant vectors and the zero-sum subspace are \(D\) and
\(A-B\), respectively. The resulting polynomial identities hold
for all \(q\). In particular, if \(Q_\ell\) is a path of length
\(\ell\) with its ends as terminals, then
\begin{equation}\label{eq:path}
 D(Q_\ell)=x^\ell,\qquad y(Q_\ell)=(-1/x)^\ell.
\end{equation}

In parallel, \(A=A_1A_2\) and \(B=B_1B_2\). Substituting
\(A_i=D_i(1+xy_i)/q\) and \(B_i=D_i(1-y_i)/q\) gives
\begin{align}
 D&=\frac{D_1D_2}{q}(1+xy_1y_2)
   =\frac{D_1D_2}{q}(1+t_1t_2/x), \label{eq:parallelD}\\
 y&=\frac{y_1+y_2+(x-1)y_1y_2}{1+xy_1y_2}, \label{eq:parallely}\\
 t&=\frac{t_1+t_2-(1-1/x)t_1t_2}{1+t_1t_2/x}. \label{eq:parallelt}
\end{align}

\section{The upper bound}\label{sec:upper}

The induction uses two terms. The first depends on the terminal
distance \(d\) and vanishes for \(d\ge g/2\). The second uses the
geometric mean of the terminal degrees, following
Le \cite[Definition~2.4 and Lemma~2.5]{Le}. This mean is
superadditive under parallel composition by Cauchy--Schwarz.
In a series composition a change in one terminal degree can increase
the mean by a factor of at most \(\sqrt{k}\), just offset by the
factor \(1/|x|\) in \eqref{eq:series} at the limiting radius.

Set
\[
 r=k^{-1/2},\qquad \delta=k^{-g/8},\qquad
 L=1000k^4,\qquad h=1+L\delta,\qquad U=11kL\sqrt{k}.
\]
In this section \(g\) is sufficiently large in terms of \(k\), and
\(|x|\ge\sqrt{k}+U\delta\). With \(\rho=|x|^{-1}\) we have
\begin{equation}\label{eq:slack}
 \rho\le rh^{-10k},\qquad
 h^{2kg+10k}\le 11/10,\qquad 1-h^{-2}\ge L\delta.
\end{equation}
The first inequality follows from
\(h^{10k}=1+10kL\delta+O_k(\delta^2)\), the second from
\(g\delta\to 0\), and the last from
\((1-h^{-2})/(L\delta)\to 2\).

For terminal degrees \(a,b\in\{1,\ldots,k\}\), define
\begin{align*}
 S(d,a,b)&=\ind_{\{d<g/2\}}\,r^{d-1}h^{2k(d-1)+a+b-2},
       \\
 E(a,b)&=\delta\sqrt{ab}\,h^{a+b}.
\end{align*}
The powers of \(h\) allow the bounds to increase when terminal
degrees increase. We will use
\begin{equation}\label{eq:coarse}
 S(d,a,b)\le (11/10)r^{d-1},\qquad
 \delta\le E(a,b)\le 2k\delta,\qquad r^{g/2}=\delta^2.
\end{equation}

\begin{proposition}\label{prop:induction}
Suppose \(g\) is sufficiently large in terms of \(k\) and
\(|x|\ge\sqrt{k}+U\delta\).
Let \(N\) be a two-terminal series-parallel network in \(\Gclass(g)\)
with terminal degrees \(a,b\le k\) and terminal distance \(d\).
Then \(D(N)\ne 0\) and
\[
 |t(N)|\le S(d,a,b)+E(a,b).
\]
\end{proposition}

\begin{proof}
We induct on the number of edges. For a single edge \(D=x\ne0\)
and \(|t|=S(1,1,1)=1\). Otherwise the two factors in the last
composition satisfy the hypotheses by Section~\ref{sec:networks}.
Write \(S,E\) for the bounds of \(N\) and \(S_i,E_i\) for those
of the factors, with distances \(d_i\).

\medskip
\noindent\emph{Parallel composition.}
Order the factors so that \(d_1\le d_2\). Then \(d=d_1\), and
\(d_1+d_2\ge g\) since shortest terminal paths in the two factors
form a cycle. Thus \(S_2=0\). By induction and \eqref{eq:coarse},
\(|t_i|\le 2\) and \(p=|t_1t_2|\le 4k\delta\le 1/2\).
In particular \eqref{eq:parallelD} gives \(D\ne0\).
Since \(\rho\le 1\), equation~\eqref{eq:parallelt} yields
\begin{align*}
 |t|&\le \frac{|t_1|+|t_2|+2p}{1-p}
       \le |t_1|+|t_2|+12p,\\
 12p&\le 12(S_1+E_1)E_2
       \le 24k\delta S_1+48k^2\delta^2.
\end{align*}
The terminal degrees satisfy \(a=a_1+a_2\), \(b=b_1+b_2\).
As \(a_i+b_i\le a+b-2\) and
\(\sum_i\sqrt{a_i b_i}\le\sqrt{ab}\), we have
\[
 S\ge h^2 S_1,\qquad E\ge h^2(E_1+E_2).
\]
Now \(h^2-1\ge 2L\delta\) and \(E_1+E_2\ge 2\delta\).
The increases in these two bounds are therefore at least
\(24k\delta S_1\) and \(48k^2\delta^2\), respectively.
This proves the claim in parallel.

\medskip
\noindent\emph{Series composition.}
Write the degree pairs as \((a,c)\) and \((e,b)\), so that
\(c+e\le k+1\) and \(d=d_1+d_2\). By \eqref{eq:series}, \(D\ne0\)
and
\[
 |t|\le \rho S_1S_2+\rho(S_1E_2+S_2E_1)+\rho E_1E_2.
\]
We have \(\rho E_1E_2\le 4k^2\delta^2\). For the first term,
\begin{equation}\label{eq:cutoff}
 \rho S_1S_2\le
 \begin{cases}
 h^{-2}S, & d<g/2,\\
 4\sqrt{k}\,\delta^2, & d\ge g/2.
 \end{cases}
\end{equation}
Indeed, below the cutoff the exponent of \(h\) in \(S\) exceeds
the sum of the two exponents by \(2k+2-c-e\ge 2\), and \(\rho\le r\).
At or above the cutoff, \eqref{eq:coarse} bounds the product with
its factor \(\rho\) by \(4r^{d-1}\le 4\sqrt{k}\,\delta^2\).

It remains to estimate the mixed terms. Their degree factors are
\[
 \frac{E_2}{E}=\sqrt{e/a}\,h^{e-a},\qquad
 \frac{E_1}{E}=\sqrt{c/b}\,h^{c-b}.
\]
If \(d_1,d_2\ge 4\), both ratios are at most \(\sqrt{k}\,h^k\), so
\begin{align*}
 \frac{\rho(S_1E_2+S_2E_1)}{E}
 &\le \frac{11}{10} h^k\bigl(r^{d_1-1}+r^{d_2-1}\bigr)\\
 &\le (11/10)^2\,2 k^{-3/2}<9/10 .
\end{align*}
Since \(E\ge\delta\), the remaining \(E/10\) exceeds
\((4k^2+4\sqrt{k})\delta^2\) for large \(g\). This suffices in
both cases of \eqref{eq:cutoff}.

Otherwise reverse the network if necessary so that \(d_1\le 3\).
The bounds are symmetric in the terminal degrees. Here we use
the full estimate for \(\rho\) in \eqref{eq:slack} to obtain
\begin{equation}\label{eq:mixed}
 \frac{\rho S_1 E_2}{E}
 \le r^{d_1}\sqrt{k}\,
       h^{-10k+2k(d_1-1)+c+e-2}
 \le h^{-2}.
\end{equation}
In fact \(r^{d_1}\sqrt{k}\le 1\) and the exponent of \(h\) is at
most \(-10k+4k+(k+1)-2=-5k-1\).

If \(d<g/2\), then
\[
 \frac{S}{S_2}=r^{d_1}h^{2kd_1+a-e}\ge r^3 .
\]
Thus \(\rho S_2E_1\le 2k\delta S_2\le (1-h^{-2})S\), since
\(Lr^3\ge 2k\). Together with \eqref{eq:cutoff} this accounts
for both terms containing \(S_2\). By \eqref{eq:mixed} the amount
\((1-h^{-2})E\ge L\delta^2\) remains available for \(\rho E_1E_2\).

If \(d\ge g/2\), then \(d_2\ge g/2-3\), whence
\(S_2\le 2r^{-4}\delta^2=2k^2\delta^2\). This gives
\(\rho S_2E_1\le 4k^3\delta^3\). In this case
\[
 (1-h^{-2})E\ge L\delta^2
 \ge (4k^2+4\sqrt{k})\delta^2+4k^3\delta^3.
\]
This covers all three terms other than \(\rho S_1E_2\), completing
the induction.
\end{proof}

For the reduced graph \(G\) from Section~\ref{sec:networks},
every terminal path in \(N=G-sv\) has length at least \(g-1\),
since \(sv\) closes it to a cycle. Hence \(S=0\) and
Proposition~\ref{prop:induction} gives \(D(N)\ne0\) and
\(|t(N)|\le 2k\delta\). Restoring the edge in parallel gives
\[
 P_G(1+x)=D(N)x\bigl(1+t(N)/x\bigr)\ne 0
\]
by \eqref{eq:parallelD}. The reduction now yields
\begin{equation}\label{eq:upper}
 R_\Delta(g)\le \sqrt{k}+U k^{-g/8}.
\end{equation}

\section{A recursive family of networks}\label{sec:construction}

We first prove the lower bound for \(g=4m\), where \(m\) is a
positive integer. Put
\[
 x_0=\sqrt{k},\qquad \eps=k^{-m/2}.
\]
Thus \(\eps=\delta\) at girth \(4m\). We construct a recursion in
which the shortest terminal path always has length \(2m\).
Its contribution at \(x=x_0\) is \(\eps^2\).

\subsection{The construction and its girth}

Let \(W(X)\) be the network obtained by adding a new edge in
series at each end of \(X\). Write \(X^{\parcomp j}\) for the
parallel composition of \(j\) copies of \(X\), and set
\[
 F(X)=W(X)^{\parcomp k}.
\]
Superscripts on \(F\) denote iteration, with \(F^0(X)=X\).
The distance increases by two at every application of \(F\).
To keep the distance fixed after a full step of our recursion,
we start one branch with \(Q_2\) and extend it by two edges at
each successive stage. We choose the lengths of the other branches
so that any cycle through two branches has length at least \(4m\).

More precisely, for \(1\le j\le m\) define
\begin{align}
 T_j(X)&=
 \begin{cases}
 Q_2,& j=1,\\
 W(H_{j-1}(X)),& 2\le j\le m,
 \end{cases} \notag\\
 H_j(X)&=T_j(X)\parcomp
          \bigl(W(F^{m-j}(X))\bigr)^{\parcomp(k-1)} .
          \label{eq:H}
\end{align}
Starting from a path, form the networks
\begin{equation}\label{eq:N}
 N_0=Q_{2m},\qquad N_{n+1}=H_m(N_n)\quad(n\ge 0).
\end{equation}
We also use the graphs \(G_{n,\ell}=N_n\parcomp Q_\ell\) for
\(\ell\in\{2m,2m+2\}\).

\begin{lemma}\label{lem:family}
Every \(N_n\) has terminal distance \(2m\) and terminal degrees
at most \(k\). The graphs \(N_n\), \(G_{n,2m}\) and \(G_{n,2m+2}\)
all belong to \(\Gclass(4m)\).
\end{lemma}

\begin{proof}
Suppose \(X\) is a two-terminal series-parallel network in
\(\Gclass(4m)\) with distance \(2m\) and terminal degrees at most
\(k\). The operation \(W\) raises each old terminal degree by one
and creates two terminals of degree one. In a parallel composition,
a simple cycle meeting more than one branch consists of terminal
paths in exactly two branches, since it cannot revisit a terminal.
It follows inductively that \(F^i(X)\) has distance \(2m+2i\)
and satisfies the same girth and degree bounds as \(X\).

In \eqref{eq:H} the first branch has distance \(2j\), by induction
starting with \(Q_2\). Each other branch has distance
\(2m+2(m-j)+2=4m-2j+2\). This is greater than \(2j\), and the sum
of any two branch distances is at least \(4m+2\). Thus \(H_j(X)\)
has distance \(2j\) and girth at least \(4m\). All \(k\) branches
have terminal degrees one, so the two new terminal degrees are
\(k\) and no internal degree exceeds \(k+1\). The branches have
disjoint interiors and distance at least two, ensuring simplicity.
This proves the required properties of \(H_m(X)\) and hence of
all \(N_n\).

Adding \(Q_\ell\) in parallel raises the terminal degrees by one
and creates only cycles of length at least \(2m+\ell\ge 4m\).
All the networks are two-terminal series-parallel, so
Lemma~\ref{lem:graph} excludes a \(K_4\) minor.
\end{proof}

\subsection{The real iteration}

For the rest of this section take \(x\in[x_0,X_*]\), where
\(X_*=x_0+1\), and put
\[
 u=x^{-2},\qquad \lambda=ku.
\]
We work with \(y\) from Section~\ref{sec:identities}. By
\eqref{eq:series} and \eqref{eq:parallely}, \(W\) acts by
\(z\mapsto uz\) and parallel composition acts by
\[
 p_x(a,b)=\frac{a+b+(x-1)ab}{1+xab}.
\]
This map takes \([0,1]^2\) into \([0,1]\) and is nondecreasing
in both arguments, as follows from symmetry and
\[
 1-p_x(a,b)=\frac{(1-a)(1-b)}{1+xab},\qquad
 \frac{\partial p_x}{\partial a}
 =\frac{(1-b)(1+xb)}{(1+xab)^2}.
\]
It has identity element \(0\). Write \(\Pi_x\) for repeated
application of \(p_x\). Associativity follows since
\(z\mapsto(1+xz)/(1-z)\) converts \(p_x\) into multiplication
on \([0,1)\), and \(p_x\) is continuous on the closed square.

For fixed \(m,x\), the maps on \([0,1]\) corresponding to \(F\)
and \(H_j\) are
\begin{align}
 f(z)&=\Pi_x(\underbrace{uz,\ldots,uz}_{k}), \notag\\
 h_j(z)&=\Pi_x\bigl(v_j(z),
    \underbrace{u f^{m-j}(z),\ldots,u f^{m-j}(z)}_{k-1}\bigr),
 \label{eq:hj}\\
 v_1(z)&=u,\qquad v_j(z)=u h_{j-1}(z)\quad (2\le j\le m).
 \notag
\end{align}
Again powers of maps denote iteration. The denominators defining
the transmissivities are nonzero throughout this real interval.
Indeed paths have \(D=x^\ell>0\), \(W\) multiplies \(D\) by
\(x^2\), and all parallel combinations above have \(1+xab>0\)
in \eqref{eq:parallelD}. The same holds for the two path closures.

Consequently, by \eqref{eq:path} and \eqref{eq:N},
\[
 y_n(x):=y(N_n)=h_m^n(u^m).
\]
The maps \(f,h_j\) are continuous and nondecreasing, with \(f(0)=0\)
and \(h_j(0)=u^j\). In particular \(y_0=h_m(0)\le h_m(y_0)=y_1\).
Induction gives \(y_n\le y_{n+1}\) and hence a pointwise limit
\begin{equation}\label{eq:Y}
 Y(x)=\lim_{n\to\infty}y_n(x)\in[0,1],\qquad Y(x)=h_m(Y(x)).
\end{equation}
The dependence of the maps and of \(Y\) on \(m\) will remain implicit.

\section{Small fixed points and discontinuity}\label{sec:fixed}

The linear coefficient of \(f\) at zero is \(\lambda\), which
equals one at \(x=x_0\). For \(h_m\) we need a lower bound that
also retains a positive quadratic term. We obtain it from just
two inputs to the last parallel composition. This choice works
even when \(k=2\).

\begin{lemma}\label{lem:quad}
There exist constants \(\eta\in(0,1)\), \(\beta>0\) and an integer
\(J\ge 1\), depending only on \(k\), such that for \(m\ge J+2\),
\(x_0\le x\le X_*\) and \(0\le z\le\eta\),
\begin{equation}\label{eq:quad}
 h_m(z)\ge u^m+B_m(x)z+\beta z^2,\qquad
 B_m(x)=(k-1)u\sum_{i=0}^{m-J-1}(u\lambda)^i .
\end{equation}
\end{lemma}

\begin{proof}
Put \(u_*=X_*^{-2}\) and \(\gamma=(x_0-1)/2>0\). Choose
\(\tau\in(0,1)\) with \(2X_*\tau\le\gamma\) and \(X_*\tau^2\le 1\).
For \(a,b\in[0,\tau]\),
\begin{equation}\label{eq:gain}
 p_x(a,b)-a-b
 =\frac{ab\bigl(x-1-x(a+b)\bigr)}{1+xab}
 \ge \frac{\gamma}{2}ab.
\end{equation}
Let \(\sigma=\tau/(1+X_*)^k\). If at most \(k\) nonnegative inputs
have sum at most \(\sigma\), every intermediate value in their
parallel combination is at most \(\tau\). Indeed, combining from
left to right and using \(p_x(a,b)\le(1+X_*)(a+b)\) on the unit
square bounds each partial value by \((1+X_*)^k\) times the
corresponding partial sum. Thus \(\Pi_x\) is at least the sum of
these inputs, and we may also retain the gain in \eqref{eq:gain}
from the first two.

Choose \(J\ge 1\) such that \(k^{-J}\le\sigma/4\) and set
\(\eta=\sigma/4\). For \(0\le w\le\eta\), the inputs to \(f(w)\)
sum to \(\lambda w\le w\), so \(f(w)\ge\lambda w\). Consequently
\begin{equation}\label{eq:iterate}
 f^i(z)\ge\lambda^i z\qquad (i\ge 0,\ 0\le z\le\eta).
\end{equation}
Indeed, by monotonicity we may apply the one-step estimate at
\(\lambda^{i-1}z\le\eta\) even if \(f^{i-1}(z)\) has left
\([0,\eta]\).

To apply the same local estimate to \(h_j\), define
\[
 Z_J=u^J,\qquad
 Z_j=uZ_{j-1}+(k-1)u\lambda^{m-j}z
        \quad (J<j\le m).
\]
Since \(u^J\le k^{-J}\le\eta\) and \(ku\le1\), induction gives
\(Z_j\le\eta\). Also \(h_J(z)\ge h_J(0)=Z_J\). At step \(j>J\)
replace the first input in \eqref{eq:hj} by \(uZ_{j-1}\) and each
other input by \(u\lambda^{m-j}z\). By induction, \eqref{eq:iterate}
and monotonicity, this gives a lower bound for \(h_j(z)\).
The replacement inputs sum to \(Z_j\le\eta\), so \eqref{eq:gain}
gives \(h_j(z)\ge Z_j\).

At the final step the first two replacement inputs have product
\[
 (uZ_{m-1})(uz)\ge (k-1)u^3\lambda z^2
                 \ge (k-1)k u_*^4 z^2,
\]
because \(m-1>J\) and hence \(Z_{m-1}\ge(k-1)u\lambda z\).
Each further input adds at least its own value. Therefore
\(h_m(z)\ge Z_m+\beta z^2\) with
\(\beta=(\gamma/2)(k-1)k u_*^4>0\). Expanding the recurrence gives
\[
 Z_m=u^{m-J}u^J+(k-1)uz\sum_{j=J+1}^m(u\lambda)^{m-j}
     =u^m+B_m(x)z,
\]
as required.
\end{proof}

The infinite sum corresponding to \(B_m\) is
\[
 B_\infty(x)=\frac{(k-1)u}{1-ku^2}.
\]
It is smooth and decreasing on \([x_0,X_*]\), with \(B_\infty(x_0)=1\).
Let \(M=1+\max_{[x_0,X_*]}|B_\infty'(x)|\). Since \(u\lambda\le1/k\),
the omitted tail is \(B_\infty(x)(u\lambda)^{m-J}\le k^{J-m}\).
The mean value theorem gives
\begin{equation}\label{eq:deficit}
 0\le 1-B_m(x)\le M(x-x_0)+k^J\eps^2.
\end{equation}
By \eqref{eq:quad}, a fixed point \(z\in[0,\eta]\) must be positive
and satisfy
\[
 1-B_m(x)\ge u^m/z+\beta z\ge 2\sqrt{\beta u^m}.
\]
When \(0\le x-x_0=O_k(\eps)\), we have \(u^m\sim\eps^2\) since
\(m\eps\to0\). Thus the deficit on the left must be at least of
order \(\eps\) for such a fixed point to exist.

\begin{proposition}\label{prop:jump}
Let
\[
 c=\min\{U/2,\sqrt{\beta}/(4M)\},\qquad
 x_-=x_0+c\eps,\qquad x_+=x_0+U\eps.
\]
For all sufficiently large \(m\), the function \(Y\) in
\eqref{eq:Y} is discontinuous at some point of \(I=[x_-,x_+]\).
\end{proposition}

\begin{proof}
For large \(m\), \(I\subseteq[x_0,X_*]\). At \(x=x_-\),
\[
 u^m=\eps^2(1+c\eps/x_0)^{-2m}\ge\eps^2/2,
 \qquad 1-B_m(x_-)\le\sqrt{\beta}\,\eps,
\]
using \(m\eps\to0\) and \eqref{eq:deficit}. For \(0\le z\le\eta\),
Lemma~\ref{lem:quad} gives
\[
 h_m(z)-z\ge \eps^2/2-\sqrt{\beta}\,\eps z+\beta z^2
           =(\sqrt{\beta}\,z-\eps/2)^2+\eps^2/4>0.
\]
By \eqref{eq:Y} we must have \(Y(x_-)>\eta\). Throughout \(I\),
the same lemma and \eqref{eq:deficit} give
\[
 h_m(\eta)-\eta\ge
 \beta\eta^2-(MU\eps+k^J\eps^2)\eta>0
\]
for large \(m\). Hence \(Y(x)\ne\eta\) everywhere on \(I\).

At \(x=x_+\) we can apply Proposition~\ref{prop:induction} to
every \(N_n\) by Lemma~\ref{lem:family}. Its distance is exactly
\(2m=g/2\), so the term \(S\) vanishes. We obtain
\[
 0\le y_n(x_+)\le 2k\eps/x_+<\eta
\]
uniformly in \(n\) for large \(m\). Hence \(Y(x_+)<\eta\).
The intermediate value theorem now rules out continuity on \(I\).
\end{proof}

\section{Accumulation of chromatic roots}\label{sec:zeros}

The two path closures supply two values that the transmissivities
must omit on any common zero-free disc. The values depend on \(x\),
but their difference never vanishes in the half-plane \(\Re x>1\).
This allows us to apply Montel's theorem as in
\cite[Section~4.1, Lemma~9]{BHR}.

\begin{proposition}\label{prop:accumulation}
For every sufficiently large \(m\) there is a real number
\(\xi_m\) with
\[
 \sqrt{k}+c k^{-m/2}\le \xi_m\le\sqrt{k}+U k^{-m/2}
\]
such that \(1+\xi_m\) is an accumulation point of nonreal
chromatic roots of the graphs \(N_n,G_{n,2m},G_{n,2m+2}\),
\(n\ge 0\).
\end{proposition}

\begin{proof}
Fix \(m\) and a point \(\xi_m\in I\) of discontinuity of \(Y|_I\)
as in Proposition~\ref{prop:jump}. Suppose there were an open disc
\(B\) about \(\xi_m\) on which all the indicated chromatic
polynomials, evaluated at \(q=1+x\), were nonzero. Shrink \(B\)
so that \(\Re x>1\) there. Then
\[
 D_n(x)=P_{N_n}(1+x)/(1+x)
\]
has no zeros on \(B\), so each \(y_n\) is holomorphic there.
For either \(\ell=2m\) or \(\ell=2m+2\),
\eqref{eq:path} and \eqref{eq:parallelD} give
\[
 P_{G_{n,\ell}}(1+x)
 =D_n(x)x^\ell\bigl(1+xy_n(x)x^{-\ell}\bigr)
 =D_n(x)\bigl(x^\ell+xy_n(x)\bigr).
\]
Hence \(y_n(x)\) avoids \(-x^{2m-1}\) and \(-x^{2m+1}\) on \(B\).
These two values are distinct, and the holomorphic functions
\[
 w_n(x)=\frac{y_n(x)+x^{2m-1}}{x^{2m-1}(1-x^2)}
\]
omit \(0\) and \(1\) there.

By Montel's theorem, a subsequence of the \(w_n\) converges locally
uniformly in the spherical metric on \(B\) to a continuous map into
the Riemann sphere. On \(I\cap B\) the full sequence has the finite
pointwise limit
\[
 w(x)=\frac{Y(x)+x^{2m-1}}{x^{2m-1}(1-x^2)}
\]
by \eqref{eq:Y}. Thus the restriction of the subsequential limit
to \(I\cap B\) equals \(w\) and is continuous there in the ordinary
complex topology. Solving for \(Y\) gives continuity at \(\xi_m\)
relative to \(I\), a contradiction.

Every disc about \(\xi_m\) therefore contains some \(x\) for which
one of the graphs has a chromatic root at \(1+x\). For large \(m\),
\(I\) lies in the interior of \([x_0,X_*]\). The positivity proved
in Section~\ref{sec:construction} excludes all real zeros in this
interval of \(x\), so the roots approaching \(1+\xi_m\) are nonreal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper bound is \eqref{eq:upper}. By Lemma~\ref{lem:family} the
graphs in Proposition~\ref{prop:accumulation} belong to
\(\Gclass(4m)\). Taking the limit of \(|q-1|\) along the roots in
that proposition yields
\[
 R_\Delta(4m)\ge \xi_m\ge\sqrt{k}+c k^{-m/2}.
\]
For real \(g\) sufficiently large take \(m=\lceil g/4\rceil\).
Then \(\Gclass(4m)\subseteq\Gclass(g)\) and \(m<g/4+1\), whence
\[
 R_\Delta(g)\ge R_\Delta(4m)
 \ge \sqrt{k}+c k^{-m/2}
 \ge \sqrt{k}+\frac{c}{\sqrt{k}}\,k^{-g/8}.
\]
This proves the theorem with \(c_\Delta=c/\sqrt{k}\) and
\(C_\Delta=U\).
\end{proof}

\section{Further questions}

Theorem~\ref{thm:main} determines the order of the excess radius.
It would be interesting to determine whether
\[
 k^{m/2}\bigl(R_\Delta(4m)-\sqrt{k}\bigr)
\]
has a limit as \(m\to\infty\), and whether the same limit holds
for the correspondingly normalised excess along the other three
integer residue classes of the girth modulo four. Restricting the
girth parameter to integers matters here, since \(R_\Delta(g)\)
is constant on each interval \((j-1,j]\).

A related question concerns the location of extremal roots.
Proposition~\ref{prop:accumulation} gives a real accumulation point
to the right of \(1+\sqrt{k}\) for each sufficiently large \(m\).
Does the rightmost real accumulation point for \(\Gclass(4m)\)
have distance \(R_\Delta(4m)+o(k^{-m/2})\) from \(1\)?

\bibliographystyle{plain}
\bibliography{refs}
\end{document}